\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}

\definecolor{nav}{RGB}{19,75,91}
\hypersetup{colorlinks=true,urlcolor=nav,linkcolor=black,citecolor=nav,pdfauthor={Jiarui Zhang},pdftitle={Uniqueness and a residual bound for a Fourier energy with entropy and a moment}}
\begin{document}
\begin{center}
{\small\sffamily\color{nav} PREPRINT\qquad JANUARY 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{nav} Uniqueness and a residual bound\\[3pt]for a Fourier energy with entropy and a moment\par}
\vspace{8pt}
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}\par}
\end{center}
\begin{abstract}
We study a scale-invariant product of the quadratic Fourier energy of a probability density, the exponential of its entropy and a power of its least centered moment. For every dimension, every moment order $p>0$ and every energy order $0<s\leq 1$, we give a proof of uniqueness up to translation and dilation. The optimizer has bounded support. After matching supports, a comparison of the two endpoint second variations yields a fourth-power remainder. This gives bounds on the infimum and the distance to an optimizer using centered ball averages of a trial residual.
\end{abstract}
\section*{1.\enspace The inequality and the optimizer}\label{the-inequality-and-the-optimizer}

For a probability density \(g\) on \(\mathbb{R}^d\) define

\[
\begin{aligned}
 \widehat g(k)&=\int e^{-ik\cdot x}g(x)\,dx,\qquad
 Q_s(g)=\frac12\int |k|^{2s}|\widehat g(k)|^2\,dk,\\
 H(g)&=-\int g\log g,\qquad
 I_p(g)=\inf_{b\in\mathbb{R}^d}\int |x-b|^p g(x)\,dx .
 \end{aligned}                                                    \tag{1}
\]

We take \(s,p>0\), finite \(Q_s\) and finite \(I_p\), with \(0\log0=0\). All logarithms are natural. Write \(\gamma=2s/p\) and

\[
U_{d,s,p}=\inf_g \big\{\log Q_s(g)+H(g)+\gamma\log I_p(g)\big\}.
                                                                    \tag{2}
\]

The three contributions scale by \(-(d+2s)\log l\), \(d\log l\) and \(2s\log l\) under the map \(x\mapsto lx\). We use the word normalized when the center attaining \(I_p\) is zero and \(I_p=1\).

\par\medskip\noindent\textbf{Theorem 1.}
Let \(d\ge1,\ 0<s\le1\) and \(p>0\).
The number in (2) is finite and attained.
There is exactly one normalized optimizer. It is supported on a closed ball, is positive in its interior and is radial and strictly decreasing in radius there, up to changes on null sets. In particular

\[
Q_s(g)\exp(H(g)) I_p(g)^{2s/p}\ge e^{U_{d,s,p}}   \tag{3}
\]

has just the translates and dilates of this one density as equality cases. Normalized minimizing sequences converge to it in \(H^s\) and in \(L^1\), with convergence of the \(p\)-th absolute moments.

At \(s=1\) the energy is proportional to \(\int|\nabla g|^2\).
The density, rather than its square root, is the function differentiated.
The Nash inequality and its entropy-power proofs [T] provide useful
context, but their equality cases do not give the optimizer of (2).
Our comparison uses the second variations at both ends of a segment.
Section 5 applies it to a trial function whose residual need only be
controlled in averages over centered balls.

\section*{2.\enspace Existence and the variable-mass formulation}\label{existence-and-the-variable-mass-formulation}

A finite \(p\)-moment about some point gives a minimizing center by continuity and coercivity. A smooth compactly supported test shows the infimum is bounded above. For normalized \(g\), the characteristic function stays within \(1/2\) of one on a ball of radius bounded below in terms of \(p\) alone, by \(|1-e^{iv}|\le C_p|v|^{\min(p,1)}\). Thus \(Q_s\) is bounded below by a positive constant. Splitting the Fourier integral at radius \(L\) gives

\[
\begin{aligned}
 \|g\|_2^2&\le C_{d,s}(L^d+L^{-2s}Q_s(g)),\\
 \int g\log g&\le \log\|g\|_2^2\le C_{d,s}+
                 \frac d{d+2s}\log Q_s(g).
 \end{aligned}                                                    \tag{4}
\]

Use Jensen for the middle inequality. The negative part of \(g\log g\) is integrable by comparison with \(\exp(-|x|^{p/2})\). More explicitly, on \(g\le1\) one has \(-g\log g\le |x|^{p/2}g+e^{-1-|x|^{p/2}}\). This proves finiteness of the infimum and bounds \(Q_s\) on normalized minimizing sequences.

Such a sequence is tight and bounded in \(H^s\). After extraction it converges weakly there, locally in \(L^2\), almost everywhere and in \(L^1\) to a probability \(g\). Entropies converge. The negative part has uniformly small tails by the preceding estimate, and the positive part is controlled by a constant times \(g^{3/2}\) on \(g\ge1\), with tail integral controlled by the \(L^2\) bound and tail mass. Lower semicontinuity gives \(I_p(g)\le\int |x|^p g\le1\). Any strict loss in this chain would give a value strictly below the infimum by (2). Thus \(g\) is normalized and minimizing, the moments converge, and so do the quadratic energies. Together with weak convergence and convergence in \(L^2\) by (4) applied to differences with their \(L^1\) norms, this gives strong \(H^s\) convergence. The subsequence argument proves the claimed convergence once uniqueness is shown.

For a nonzero nonnegative \(f\) of arbitrary mass set

\[
M=\int f,\qquad I=\int |x|^p f,\qquad
  F(f)=Q_s(f)-\int f\log f+\gamma M\log(I/M).                     \tag{5}
\]

Here the origin is fixed. With \(u=f/M\), division by \(M\) gives \(M Q_s(u)-\log M+H(u)+\gamma\log(I/M)\). Minimizing over \(M\) gives

\[
F(f)\ge(1+U_{d,s,p})M,\qquad
    Q_s(f)=M\quad\text{at equality}.                             \tag{6}
\]

Conversely every probability optimizer centered at zero can be made an equality case by setting \(f=u/Q_s(u)\). Any dilation can be followed by this choice of mass. This freedom will let us match supports exactly.

Write \(A_s=(2\pi)^d(-\Delta)^s/2\) in the Fourier multiplier convention, so \(Q_s(f)=\langle A_s f,f\rangle\). Put \(U=U_{d,s,p}\). A normalized optimizer with mass adjusted as above satisfies \(I=M\) and minimizes

\[
J(f)=Q_s(f)-\int f\log f+\gamma\int |x|^p f-(1+\gamma+U)M
                                                               \tag{7}
\]

with minimum zero. This follows from \(\log r\le r-1\) in (5). On any open set where \(f\) is locally bounded below by positive constants the first two variations of (7) give

\[
\begin{aligned}
     2A_s f&=\log f+2+\gamma+U-\gamma |x|^p,\\
         \int\frac{h^2}f&\le2Q_s(h)
               \qquad(h\text{ smooth and compactly supported there}).
 \end{aligned}                                                    \tag{8}
\]

The equation holds in distributions. Smooth tests with either sign are legitimate on such sets. We shall also use the sharper second variation from (5).

\section*{3.\enspace Identifying the support}\label{identifying-the-support}

Symmetric decreasing rearrangement [B] about zero preserves entropy, decreases the moment about zero, and does not increase \(Q_s\) for \(0<s\le1\). For \(s<1\) the last assertion follows by integrating the Riesz rearrangement inequality for the heat kernel in the representation of \(|\xi|^{2s}\) by \(1-e^{-t|\xi|^2}\) against \(c_s t^{-1-s}dt\), with \(c_s>0\). For the original density the Fourier integrands are dominated by \((1+|\xi|^2)|\widehat g|^2\) at the endpoint. The endpoint follows by letting \(s\) increase to one, by Fatou on the rearranged side. The moment comparison is strict unless every superlevel set, for almost every level, is a ball centered at zero up to null sets. This follows by comparing the weight \(|x|^p\) inside and outside the ball of the same volume and using layer cake. Thus every centered optimizer is radial nonincreasing.

Its positivity set is a ball, possibly the whole space at this stage. On compact subsets of the open ball the essential lower bound is positive. If the ball were unbounded, test the first equation of (8) with a translate to infinity of one fixed nonnegative smooth test of positive integral. The left side is uniformly bounded by Cauchy--Schwarz for \(Q_s\), while the right side tends to minus infinity since \(\log f\le f\) and the trap grows. Hence the ball is bounded.

There can be no positive plateau on a nonempty radial interval. For \(s=1\) the Laplacian vanishes in its interior, contradicting (8). For \(0<s<1\) use the singular integral there. On a smaller open annulus the kernel encounters no singularity where \(f(x)-f(y)\) is nonzero. Its average over a source sphere of radius \(b\) is strictly increasing with \(|x|<b\) and strictly decreasing with \(|x|>b\). Indeed for the first assertion the spherical average of \(|x-y|^{-d-2s}\) is a smooth radial strictly subharmonic function for \(|x|<b\), by its positive Laplacian. For the second, differentiate each kernel along the ray. These arguments also apply to the two-point sphere in dimension one. On the plateau, inner sources have \(f(x)-f(y)\le0\) and outer sources the reverse sign. Thus \((-\Delta)^s f\) is nondecreasing there while the right side of (8) is strictly decreasing. This proves strict radial decrease in the stated sense.

\section*{4.\enspace A comparison from the two second variations}\label{a-comparison-from-the-two-second-variations}

Let \(\Omega\) be a ball or an interval. Write \(X_\Omega\) for functions in \(H^s(\mathbb{R}^d)\) vanishing almost everywhere off \(\overline\Omega\). Smooth functions compactly supported in \(\Omega\) are dense in \(X_\Omega\), by first contracting slightly about the center and then mollifying. The quadratic energy controls the \(H^s\) norm there. Indeed the integral of \(|\widehat h|^2\) in a sufficiently small frequency ball is bounded by half the full integral using \(\|h\|_1\le|\Omega|^{1/2}\|h\|_2\). The remaining frequencies are controlled by \(Q_s\).

\subsection*{4.1.\enspace Stable endpoints force convexity}\label{stable-endpoints-force-convexity}

We call \(f\) stable for \(F\) on \(\Omega\) if it belongs to \(X_\Omega\), is nonnegative with positive essential lower bound on each compact subset of \(\Omega\), and

\[
2Q_s(h)\ge\int_\Omega\frac{h^2}f
      +\gamma M\left(\frac{\int |x|^p h}{I}-\frac{\int h}{M}\right)^2
                                                                    \tag{9}
\]

for all smooth \(h\) supported compactly in \(\Omega\). This is precisely nonnegativity of the second variation of (5). It holds at equality in (6) for positive interiors. It extends to all \(h\in X_\Omega\) by density, almost everywhere subsequences and Fatou\textquotesingle s lemma. It also makes the entropy first variation continuous there since \(\int_\Omega f(1+|\log f|)^2<\infty\).

\par\medskip\noindent\textbf{Lemma 2 (endpoint comparison).} Suppose \(f_0,f_1\) are stable on the same \(\Omega\), put \(h=f_1-f_0\), \(f_t=f_0+t h\), and let \(M_*=\max(\int f_0,\int f_1)\). Then

\[
\begin{aligned}
 F(f_1)-F(f_0)-F'(f_0)[h]\ \ge\ &
   \tfrac13 F''(f_0)[h,h]+\tfrac16 F''(f_1)[h,h]\\
 &+\frac{\|h\|_1^4}{12M_*^3}. 
 \end{aligned}                                                    \tag{10}
\]

\par\smallskip\noindent\textit{Proof.} Along the chord the moments \(M_t,I_t\) are affine. Writing \(J(t)=F(f_t)\) gives

\[
J''(t)=2Q_s(h)-\int \frac{h^2}{f_t}
                   -\gamma\frac{(I'_tM_t-M'_tI_t)^2}{M_t I_t^2}.
                                                                    \tag{11}
\]

The numerator of the last fraction is constant and \(1/(M_t I_t^2)\) is log-convex, hence convex. The second derivative of \(\int h^2/f_t\) in the open interval is \(2\int h^4/f_t^3\ge 2\|h\|_1^4/M_*^3\) by Hölder. Differentiation on compact subintervals is justified since \(|h|\le C f_t\) there. The second derivatives extend continuously to both endpoints by (9) and domination with \(h^2/f_0+h^2/f_1\). For the first derivative, use
\( |\log f_t|\le |\log f_0|+|\log f_1| \) inside the ball.
The products with \(|h|\) are integrable by Cauchy--Schwarz with the weights \(f_i\)
and the extended stability inequalities. Thus

\[
J''(t)\ge(1-t)J''(0)+tJ''(1)+t(1-t)\frac{\|h\|_1^4}{M_*^3}.
\]

Integrating against \(1-t\) gives (10), since the three
weights have integrals \(1/3,1/6,1/12\), respectively. In particular
\(J''(t)>0\) in the open segment if the endpoints are distinct.

\subsection*{4.2.\enspace Symmetry and uniqueness}\label{symmetry-and-uniqueness}

Now take any two centered optimizing probabilities in the range of Theorem 1. Dilate each about the origin so their support balls agree. Adjust each mass by (6). The profiles are stable endpoints for the uncentered functional (5), and their values of \(F-(1+U)M\) are both zero. The chord is strictly convex unless they agree. Undoing the amplitude and scale makes the normalized probabilities identical. This proves uniqueness and completes Theorem 1.

\section*{5.\enspace Certifying a profile without knowing the infimum}\label{certifying-a-profile-without-knowing-the-infimum}

Suppose \(\Omega\) is the unit ball in the range of Theorem 1. Let \(u\) be a nonnegative trial in \(X_\Omega\) with \(Q_s(u)=M_u=\int u\), stable in the sense of (9). Assume \(F'(u)\) is represented in \(\Omega\) by \(F(u)/M_u+r(x)\), with the representation valid on \(X_\Omega\). In particular \(\int ru=0\) by the choice of amplitude. Put

\[
\epsilon=\max\left(0,-\inf_{0<a\le1}
                  \frac{1}{|B_a|}\int_{B_a}r(x)\,dx\right),
             \qquad B_a=\{x:|x|<a\},
\]

assuming the integrals of \(|r|\) against the profiles are finite. A pointwise lower bound \(r\ge-\epsilon\) is sufficient, but radial averages can be much sharper.

\par\medskip\noindent\textbf{Corollary 3.} For the true optimizer \(f\) adjusted to the same support and \(Q_s(f)=M_f\),

\[
\begin{aligned}
 F(u)/M_u-1-\epsilon&\le U\le F(u)/M_u-1,\\
 \|u-f\|_1&\le(12\epsilon)^{1/4}\max(M_f,M_u).
 \end{aligned}                                                    \tag{12}
\]

In particular stationarity up to a constant and the nonnegative second variation certify global optimality within this test. By (10),

\[
(1+U-F(u)/M_u)M_f
        \ge \int r f+\frac{\|u-f\|_1^4}{12\max(M_f,M_u)^3}.
\]

For clarity, the layer-cake integral is obtained by writing
\(f=\int_0^\infty {\bf1}_{\{f>v\}}\,dv\). The superlevel sets
are centered balls up to null sets, so \(\int r f\ge-\epsilon M_f\).
The upper bound on \(U\) follows from (6). Use the nonpositive
left side in the previous display to obtain
\(\|u-f\|_1^4\le12\epsilon M_f\max(M_f,M_u)^3\), proving (12).

\section*{Verification and provenance}
\begingroup\small
The Lean files check the affine numerator, a reciprocal identity over the reals and the algebraic deduction of a certificate from comparison and averaging hypotheses. The script \texttt{verify.py} checks 5,103 discrete chord samples and 1,250 finite layer inequalities using rational arithmetic. A negative example tests the need for monotonicity in the averaging step. The analytic existence, rearrangement and differentiation arguments are outside this verification.

This article revises part of an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/ac753362ee1eec3bae316aa7ad30d31433d0776c/27-Unique-Profiles-for-a-Fourier-Energy.pdf}{earlier public preprint}. Generative AI contributed substantially to the mathematical arguments and writing. OpenAI Codex assisted with literature comparisons, revision, Lean proofs and finite checks. Selected chord identities were adapted from a Gemini-assisted Lean development. No external peer review is claimed.\par\endgroup
\section*{References}
\begingroup\small
[B] A. Burchard, \href{https://www.math.toronto.edu/almut/rearrange.pdf}{A short course on rearrangement inequalities}, Riesz rearrangement and the heat kernel.

[T] G. Toscani, \href{https://mate.unipv.it/toscani/publi/Nash.pdf}{An information-theoretic proof of Nash's inequality}.
\endgroup

\end{document}